\documentclass[11pt]{article}

\usepackage{amsmath,amssymb,amsthm,mathtools,array,booktabs,enumitem}
\usepackage[hidelinks]{hyperref}

\allowdisplaybreaks

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\C}{\mathbb{C}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}

\newcommand{\T}{\mathbb{T}}
\newcommand{\cC}{\mathcal{C}}
\newcommand{\cB}{\mathcal{B}}
\newcommand{\cP}{\mathcal{P}}

\newcommand{\per}{\operatorname{per}}
\newcommand{\tr}{\operatorname{Tr}}

\newcommand{\conv}{\operatorname{conv}}

\newcommand{\SU}{\mathrm{SU}}

\newcommand{\POS}{\mathrm{POS}}
\newcommand{\PSD}{\mathrm{PSD}}

\title{Cholesky Sums of Squares for Werner Witnesses:\\Exactness at Three Sites and Failure at Four}
\author{Akram Younso\\{\small Project director and contact}}
\date{January 1, 2027}

\begin{document}

\maketitle

\begin{abstract}
We characterize nonnegative Hermitian permutation forms on three-site Gram matrices by two scalar inequalities and two positive semidefinite blocks of size two, with an explicit rank-two version. At four sites a nonnegative principal-minor inequality has no such Cholesky sum of squares. An exact dual certificate proves the failure in the specified order. In the other direction, the Cholesky cone strictly contains the cone of decomposable witnesses for every local dimension at least three and every number of sites at least three, and for qubits from four sites on.
\end{abstract}
\section{Permutation forms and entanglement witnesses}
A product vector tests a permutation operator through the Gram matrix of its local vectors. This observation links inequalities for matrices with multipartite Werner states. Eggeling and Werner~\cite{EggelingWerner2001} describe the separable tripartite body. We study its dual through a fixed triangular factorization. Related approaches include trace polynomials and semidefinite hierarchies~\cite{Huber2021,HuberMaassen2021,HKMV2022,RicoHuber2024}. The order matters: a failure for the fixed cone below need not be a failure for the convex hull over orders.

We write $U_p(\otimes_i v_i)=\otimes_i v_{p(i)}$, using zero-based one-line tuples in the certificates. In particular $U_{(120)}$ and $U_{(201)}$ denote the two cyclic shifts, while two-index subscripts denote swaps. Write $H_{C_3,\omega}=\sum_{p\in S_3}U_p-I-\omega U_{(120)}-\omega^2U_{(201)}$. Its product expectation is $\per(A)-d_\omega^{C_3}(A)$, where the subtracted sum weights the identity and the two shifts by $1,\omega,\omega^2$ respectively. For $n\ge3$ define $L_{n,C_3,\omega}$ by replacing the first sum by the full $S_n$ sum and extending the subtracted operators by identities.
Fix integers $1\le d\le n$, let $B_{n,d}^+$ be the set of $n\times d$ complex matrices $L=(L_{ij})$ with $L_{ij}=0$ for $j>i$ and real leading diagonal entries $r_i:=L_{ii}\in\R$ ($1\le i\le d$), so $L\mapsto LL^*$ surjects onto the variety $\PSD_n^{(d)}(\C)$ of complex PSD matrices of rank at most~$d$. Let $\POS_n(\C^d)$ be the cone of Hermitian multilinear forms
\[
f(A) \;=\; \sum_{\sigma\in S_n} c_\sigma \prod_{i=1}^n A_{i,\sigma(i)} \qquad (c_{\sigma^{-1}}=\overline{c_\sigma})
\]
that are nonnegative on $\PSD_n^{(d)}(\C)$, and write $\POS_n(\C):=\POS_n(\C^n)$. Let $\cC_{\mathrm{CB}}^{(d)}(n)\subseteq\POS_n(\C^d)$ be the degree-$0$ gauge-slice Borel--Cholesky cone (Definition~\ref{def:cb-cone}) over the monomial basis $\cB_n^{(d)}$ of dimension $(2d-1)!!(2d)^{n-d}$ (with $r_1^2$ factored out), write $\cC_{\mathrm{CB}}(n):=\cC_{\mathrm{CB}}^{(n)}(n)$, and let $\widehat{\cC}_{\mathrm{CB}}^{(d)}(n):=\conv\bigcup_{\pi\in S_n}\pi\cdot\cC_{\mathrm{CB}}^{(d)}(n)$. Let $\cP_{\mathrm{PT}}(n,d)$ be the cone of forms $F_H(A)=\langle\bigotimes_{i=1}^n v_i, H\bigotimes_{i=1}^n v_i\rangle$ ($A_{ij}=\langle v_i,v_j\rangle$) arising from operators $H=\sum_{J\subseteq\{1,\dots,n\}} X_J^{\Gamma_J}$ ($X_J\succeq 0$) on $(\C^d)^{\otimes n}$ that are positive on all PPT states.

\begin{theorem}[Exactness at $n=3$ and closed-form dual of Eggeling--Werner]\label{thm:n3-exact}
Every $f\in\POS_3(\C)$ has the form
\[
f(A) \;=\; c_0 A_{11}A_{22}A_{33} + c_{12}|A_{12}|^2 A_{33} + c_{13}|A_{13}|^2 A_{22} + c_{23}|A_{23}|^2 A_{11} + 2\operatorname{Re}\bigl(\zeta\, A_{12}A_{23}A_{31}\bigr)
\]
with $c_0,c_{12},c_{13},c_{23}\in\R$ and $\zeta\in\C$. Set $x:=c_0+c_{12}$, $y:=c_0+c_{13}$, $z:=c_0+c_{23}$, and $s:=x+y+z+2(\operatorname{Re}\zeta-c_0)=f(J_3)$. Then:
\begin{enumerate}[label=(\alph*),leftmargin=2em]
\item $f\in\POS_3(\C)$ if and only if $c_0,x,y,z,s\ge 0$ and
\begin{equation}\label{eq:pos3-closed}
(\operatorname{Im}\zeta)^2 + (\operatorname{Re}\zeta - c_0)^2 \;\le\; xy + xz + yz + 2\sqrt{xyzs}.
\end{equation}
\item $f\in\POS_3(\C^2)$ if and only if $x,y,z,s\ge 0$ and~\eqref{eq:pos3-closed} holds (dropping only $c_0\ge 0$).
\item Every such $f$ admits an explicit Borel--Cholesky representation with at most $5$ squared terms (four $\T^2$ blocks of maximum size~$2$), and hence
\[
\cC_{\mathrm{CB}}(3) \;=\; \POS_3(\C)
\qquad\text{and}\qquad
\cC_{\mathrm{CB}}^{(2)}(3) \;=\; \POS_3(\C^2).
\]
\end{enumerate}
\end{theorem}

\begin{theorem}[Strict separation from PPT for all $n\ge 3$ and for four qubits]\label{thm:separation}
\leavevmode
\begin{enumerate}[label=(\alph*),leftmargin=2em]
\item \emph{Universal inclusion:} For all $1\le d\le n$, $\cP_{\mathrm{PT}}(n,d)\subseteq \bigcap_{\pi\in S_n}\pi\cdot\cC_{\mathrm{CB}}^{(d)}(n)\subseteq\cC_{\mathrm{CB}}^{(d)}(n)\subseteq\widehat{\cC}_{\mathrm{CB}}^{(d)}(n)$.
\item \emph{Exact four-term SOS for $C_3$:} For $\omega=e^{2\pi i/3}$ and $L=\bigl(\begin{smallmatrix}r_1&0&0\\x&r_2&0\\y&z&r_3\end{smallmatrix}\bigr)$ ($A=LL^*$),
\begin{equation}\label{eq:c3-sos}
\begin{aligned}
\per(A)-d_\omega^{C_3}(A) \;=\; r_1^2\biggl(
&r_3^2|x|^2
+\Bigl|r_2 y + \frac{2-\omega^2}{\sqrt{7}}\,xz\Bigr|^2 \\
&+\Bigl|r_2 z + \Bigl(1-\frac{1}{\sqrt{7}}\Bigr)(2-\omega)\,\bar{x}y\Bigr|^2
+(2\sqrt{7}-2)|x|^2|y|^2\biggr),
\end{aligned}
\end{equation}
and for all $n\ge 3$, $H^{(n)}:=H_{C_3,\omega}\otimes I_{\C^n}^{\otimes(n-3)}$ satisfies $F_{H^{(n)}}\in\cC_{\mathrm{CB}}(n)$.
\item \emph{Exact $\SU(3)$-Werner PPT separation ($d\ge 3$, all $n\ge 3$):} The operator on $(\C^3)^{\otimes 3}$ given by
\begin{equation}\label{eq:rho3}
\rho_3 \;:=\; \frac{1}{354}\Bigl(13\,I + U_{(01)} + U_{(12)} + U_{(02)} + (-4+2i)U_{(120)} + (-4-2i)U_{(201)}\Bigr)
\end{equation}
satisfies $\rho_3=\rho_3^*$, $\tr(\rho_3)=1$, $\rho_3\succ 0$, $\rho_3^{\Gamma_0},\rho_3^{\Gamma_1},\rho_3^{\Gamma_2}\succ 0$, and $\tr(H_{C_3,\omega}\rho_3)=\frac{12-8\sqrt{3}}{59}\approx -0.03146452<0$. Lifting $\rho_n:=\iota(\rho_3)\otimes|e_3\rangle\langle e_3|\otimes\cdots\otimes|e_{n-1}\rangle\langle e_{n-1}|$ yields $\cP_{\mathrm{PT}}(n,n)\subsetneq\cC_{\mathrm{CB}}(n)\subseteq\widehat{\cC}_{\mathrm{CB}}(n)$ and $L_{n,C_3,\omega}\notin\cP_{\mathrm{PT}}(n,n)$ for all $n\ge 3$.
\item \emph{Exact rational four-qubit PPT separation ($\cP_{\mathrm{PT}}(4,2)\subsetneq\cC_{\mathrm{CB}}^{(2)}(4)$):} There exist an explicit rational Hermitian witness $H_4^{\mathrm{q2}}=\sum_{\sigma\in S_4} c_\sigma U_\sigma$ on $(\C^2)^{\otimes 4}$ (Table~\ref{tab:q4}) and an explicit rational $U(2)^{\otimes 4}$-invariant density matrix $\rho_{4,\Q}$ on $(\C^2)^{\otimes 4}$ such that:
\begin{itemize}[leftmargin=1.4em]
\item $F_{H_4^{\mathrm{q2}}}\in\cC_{\mathrm{CB}}^{(2)}(4)$ via an exact rational Gram matrix $Q_\Q\succ 0$ across all $20$ $\T^3$ blocks ($\max$ block size~$4$, $|\cB_4^{(2)}|=48$, $K=22$), verified by exact rational $LDL^*$ pivots;
\item $\rho_{4,\Q}$ and all seven independent partial transposes $\rho_{4,\Q}^{\Gamma_J}$ (for every $1$-qubit cut and every $2$-qubit cut $\{0,1\}$, $\{0,2\}$, $\{0,3\}$) are strictly positive definite by exact rational $LDL^*$ pivots;
\item $\tr(H_4^{\mathrm{q2}}\rho_{4,\Q})=-\frac{15961}{315000}\approx -0.05066984<0$.
\end{itemize}
\end{enumerate}
\end{theorem}

\begin{theorem}[Sharp exactness phase diagram]\label{thm:phase}
For the full-rank cones $\cP_{\mathrm{PT}}(n,n)\subseteq\cC_{\mathrm{CB}}(n)\subseteq\POS_n(\C)$:
\begin{enumerate}[label=(\alph*),leftmargin=2em]
\item $n=2$: $\cP_{\mathrm{PT}}(2,2)=\cC_{\mathrm{CB}}(2)=\POS_2(\C)$.
\item $n=3$: $\cP_{\mathrm{PT}}(3,3)\subsetneq\cC_{\mathrm{CB}}(3)=\POS_3(\C)$.
\item $n\ge 4$: $\cP_{\mathrm{PT}}(n,n)\subsetneq\cC_{\mathrm{CB}}(n)\subsetneq\POS_n(\C)$. In particular, the principal-minor Rota inequality
\begin{equation}\label{eq:rota2}
F_{\mathrm{Rota},2}(A) \;:=\; 2\bigl(\det A_{\{0,2\}}\det A_{\{1,3\}} + \det A_{\{0,3\}}\det A_{\{1,2\}}\bigr) - \det A_{\{0,1\}}\det A_{\{2,3\}}
\end{equation}
satisfies $F_{\mathrm{Rota},2}\in\POS_4(\C)$ (by the Euclidean Ptolemy inequality), while $F_{\mathrm{Rota},2}\notin\cC_{\mathrm{CB}}(4)$ is certified by an exact rational strictly positive-definite Farkas dual $Y_\Q\succ 0$ across all $47$ blocks of $\cB_4$ with $\langle y_\Q, b_{F_{\mathrm{Rota},2}}\rangle = -\frac{101}{1250} < 0$. Lifting $F_{\mathrm{Rota},2}(A_{[4]})\prod_{k=5}^n A_{kk}$ extends strict separation $\cC_{\mathrm{CB}}(n)\subsetneq\POS_n(\C)$ to all $n\ge 4$.
\end{enumerate}
\end{theorem}
\section{Dimension-\texorpdfstring{$d$}{d} Borel--Cholesky positivity geometry}\label{sec:pillar2}

\subsection{Definitions and \texorpdfstring{$\T^{n-1}$}{T\^{}\{n-1\}} torus block-diagonalization}

For $1\le d\le n$, every $A\in\PSD_n^{(d)}(\C)$ factors as $A=LL^*$ with $L\in B_{n,d}^+$ ($L_{ij}=0$ for $j>i$, $r_i:=L_{ii}\in\R$ for $1\le i\le d$). For any Hermitian multilinear form $f(A)=\sum_{\sigma\in S_n}c_\sigma\prod_i A_{i,\sigma(i)}$, every entry in row~$1$ and column~$1$ of $LL^*$ contains the factor $r_1$, so $f(LL^*)=r_1^2 P_f(L,\overline{L})$, where $P_f$ has exact degree~$2$ in the variables $\mathcal{R}_i^{(d)}:=\{r_i:i\le d\}\cup\{L_{ij},\overline{L_{ij}}:1\le j<\min(i,d+1)\}$ of each row $i\in\{2,\dots,n\}$.

\begin{definition}[Dimension-$d$ Cholesky--Borel basis and cones]\label{def:cb-cone}
Define the half-degree row-multilinear monomial basis
\[
\cB_n^{(d)} \;:=\; \Bigl\{\prod_{i=2}^n m_i : m_i\in\mathcal{R}_i^{(d)}\Bigr\},
\qquad
\bigl|\cB_n^{(d)}\bigr| \;=\; (2d-1)!!\,(2d)^{n-d}.
\]
The \emph{degree-$0$ dimension-$d$ Borel--Cholesky cone} $\cC_{\mathrm{CB}}^{(d)}(n)$ consists of all Hermitian multilinear forms $f$ such that $f(LL^*)=r_1^2\,m^* Q\,m$ for some Hermitian PSD matrix $Q\succeq 0$ indexed by $\cB_n^{(d)}$. Set $\cC_{\mathrm{CB}}(n):=\cC_{\mathrm{CB}}^{(n)}(n)$ and $\widehat{\cC}_{\mathrm{CB}}^{(d)}(n):=\conv\bigcup_{\pi\in S_n}\pi\cdot\cC_{\mathrm{CB}}^{(d)}(n)$.
\end{definition}

Note the dramatic compression at low local dimension: $|\cB_3^{(2)}|=12$ (vs.\ $|\cB_3|=15$) and $|\cB_4^{(2)}|=48$ (vs.\ $|\cB_4|=105$, $|\cB_4^{(4)}|$ with max block size~$5$).

\begin{proposition}[$\T^{n-1}$ torus block-diagonalization]\label{prop:torus}
Let $\T^{n-1}=\{(e^{i\theta_1},\dots,e^{i\theta_n})\in(S^1)^n:\theta_1=0\}$ act on $B_{n,d}^+$ by $L\mapsto U_\theta L U_{\theta,[d]}^*$, where $U_\theta=\operatorname{diag}(e^{i\theta_1},\dots,e^{i\theta_n})$ and $U_{\theta,[d]}=\operatorname{diag}(e^{i\theta_1},\dots,e^{i\theta_d})$. Then $A_{ij}\mapsto e^{i(\theta_i-\theta_j)}A_{ij}$, every Hermitian multilinear form $f$ is $\T^{n-1}$-invariant, every $m\in\cB_n^{(d)}$ is a weight vector of $\T^{n-1}$, and Haar-averaging any $Q\succeq 0$ representing $f$ yields a block-diagonal PSD matrix $\overline{Q}=\bigoplus_{w\in\Z^{n-1}}Q_w\succeq 0$ representing $f$.
\end{proposition}

\begin{proof}
$(U_\theta L U_{\theta,[d]}^*)_{ij}=e^{i(\theta_i-\theta_j)}L_{ij}$ fixes $r_i$ ($i\le d$), leaves $\prod_i A_{i,\sigma(i)}$ invariant ($\sum_i(\theta_i-\theta_{\sigma(i)})=0$), and acts diagonally on $\cB_n^{(d)}$ via $D(\theta)=\operatorname{diag}(e^{i\langle w(m),\theta\rangle})$. Averaging $\int_{\T^{n-1}}D(\theta)^*QD(\theta)\,d\theta$ kills all cross-weight entries and preserves PSDness.
\end{proof}

\subsection{Proofs of Theorems~\ref{thm:n3-exact}--\ref{thm:phase}}

\begin{proof}[Proof of Theorem~\ref{thm:n3-exact}]
Write $L=\bigl(\begin{smallmatrix}r_1&0&0\\X&r_2&0\\Y&W&r_3\end{smallmatrix}\bigr)$ ($r_i\in\R$, $X,Y,W\in\C$; set $r_3=0$ for $\PSD_3(\C^2)$). Recall $x=c_0+c_{12}$, $y=c_0+c_{13}$, $z=c_0+c_{23}$, $r=\operatorname{Re}\zeta-c_0$, $s=x+y+z+2r$. For \emph{any} $\alpha,\beta\in\C$ with $\alpha+\beta=c_{23}+\zeta$, direct expansion (verified identically in \texttt{sympy} in \texttt{verify.py}) yields
\begin{equation}\label{eq:pos3-sos}
\begin{aligned}
\frac{f(LL^*)}{r_1^2} \;=\; c_0 r_2^2 r_3^2 + x r_3^2|X|^2
&+ \Bigl(y r_2^2|Y|^2 + x|XW|^2 + 2\operatorname{Re}\bigl(\alpha\, r_2 Y\overline{XW}\bigr)\Bigr) \\
&+ \Bigl(z r_2^2|W|^2 + s|XY|^2 + 2\operatorname{Re}\bigl(\beta\, r_2\overline{W}\,\overline{X}Y\bigr)\Bigr).
\end{aligned}
\end{equation}
\emph{Sufficiency and exactness:} Notice $|c_{23}+\zeta|^2=(z+r)^2+(\operatorname{Im}\zeta)^2$ and $xy+zs-(z+r)^2=xy+xz+yz-r^2$, so~\eqref{eq:pos3-closed} is algebraically equivalent to
\[
|c_{23}+\zeta| \;\le\; \sqrt{xy}+\sqrt{zs}.
\]
When $c_0,x,y,z,s\ge 0$ (or $x,y,z,s\ge 0$ with $r_3=0$) and $|c_{23}+\zeta|\le\sqrt{xy}+\sqrt{zs}$, choose $\alpha,\beta\in\C$ with $\alpha+\beta=c_{23}+\zeta$, $|\alpha|\le\sqrt{xy}$, and $|\beta|\le\sqrt{zs}$ (e.g., split proportionally to $\sqrt{xy}$ and $\sqrt{zs}$, or $\alpha=\beta=0$ if $c_{23}+\zeta=0$). Then both $2\times 2$ blocks in~\eqref{eq:pos3-sos} are PSD Hermitian forms in $(r_2 Y, XW)$ and $(r_2 W, \overline{X}Y)$, yielding at most $5$ Hermitian squares in $\cB_3$ (at most $3$ in $\cB_3^{(2)}$ when $r_3=0$). Hence $f\in\cC_{\mathrm{CB}}(3)$ (resp.\ $\cC_{\mathrm{CB}}^{(2)}(3)$).

\emph{Necessity:} If $f\in\POS_3(\C)$, evaluating at $I_3$ gives $c_0\ge 0$. For $f\in\POS_3(\C^2)$ (hence also for $\POS_3(\C)$), evaluating at the three rank-$2$ correlation matrices with a single nonzero off-diagonal entry of modulus~$1$ gives $x,y,z\ge 0$, and evaluating at the rank-$1$ matrix $J_3$ gives $s=f(J_3)\ge 0$. Finally, suppose $R:=|c_{23}+\zeta|>\sqrt{xy}+\sqrt{zs}$, and write $c_{23}+\zeta=Re^{i\theta}$. Setting $r_1=1$, $r_3=0$ (rank~$\le 2$), $r_2=1$, $X=t>0$, $Y=-e^{-i\theta/2}u$, $W=e^{i\theta/2}v$ ($u,v>0$) in~\eqref{eq:pos3-sos} yields
\[
f(LL^*) \;=\; (yu^2+xt^2v^2) + (zv^2+st^2u^2) - 2Rtuv.
\]
Put $v=1$. If $x,y,z,s>0$, take $t=(yz/(xs))^{1/4}$ and $u=(xz/(ys))^{1/4}$. The expression becomes $2tu(\sqrt{xy}+\sqrt{zs}-R)<0$. If any coefficient vanishes, first increase all four coefficients by a sufficiently small $\epsilon>0$ with $R$ held fixed. The strict inequality persists by continuity. The same test parameters give a negative value for the original expression, since each coefficient was increased on a nonnegative monomial. This contradicts positivity also on the boundary.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:separation}]
\emph{(a)} Let $H=\sum_J X_J^{\Gamma_J}$ with $X_J\succeq 0$ on $(\C^d)^{\otimes n}$. For $L\in B_{n,d}^+$ with rows $u_i\in\C^d$, set $v_i:=\overline{u_i}$. Under the physics inner product $\langle a,b\rangle:=\sum_t\overline{a_t}b_t$, $\langle v_i,v_j\rangle=(LL^*)_{ij}=A_{ij}$ and $\langle\bigotimes_i v_i, X_J^{\Gamma_J}\bigotimes_i v_i\rangle=\langle\bigotimes_i w_{i,J}, X_J\bigotimes_i w_{i,J}\rangle$, where $w_{i,J}=v_i$ ($i\notin J$) or $u_i$ ($i\in J$). Since $u_1=(r_1,0,\dots,0)^T$ is real, $w_{1,J}=r_1 e_1$ pulls out $r_1^2$, and each coordinate of $\bigotimes_{i=2}^n w_{i,J}$ lies in $\cB_n^{(d)}$. Writing $X_J=\sum_\alpha z_{J,\alpha}z_{J,\alpha}^*$ puts $F_H\in\cC_{\mathrm{CB}}^{(d)}(n)$. Permutation invariance of $\cP_{\mathrm{PT}}(n,d)$ gives inclusion in the intersection over all $\pi\in S_n$.

\emph{(b)} Expanding~\eqref{eq:c3-sos} in \texttt{sympy} yields residual~$0$ (\texttt{verify.py}). For $n\ge 3$, multiplying~\eqref{eq:c3-sos} by $\prod_{k=4}^n A_{kk}=\prod_{k=4}^n(r_k^2+\sum_{j<k}|L_{kj}|^2)$ places $F_{H^{(n)}}\in\cC_{\mathrm{CB}}(n)$.

\emph{(c)} Exact \texttt{sympy} verification confirms $\rho_3=\rho_3^*$, $\tr(\rho_3)=1$,
\begin{align*}
\operatorname{spec}(\rho_3) &\;=\; \Bigl\{\tfrac{4}{177}\,(10),\;\tfrac{17-2\sqrt{3}}{354}\,(8),\;\tfrac{17+2\sqrt{3}}{354}\,(8),\;\tfrac{1}{177}\,(1)\Bigr\} \;\subset\; (0,\infty), \\
\operatorname{spec}(\rho_3^{\Gamma_0})=\operatorname{spec}(\rho_3^{\Gamma_1})=\operatorname{spec}(\rho_3^{\Gamma_2}) &\;=\; \Bigl\{\tfrac{2}{59}\,(6),\;\tfrac{7}{177}\,(15),\;\tfrac{6-\sqrt{33}}{177}\,(3),\;\tfrac{6+\sqrt{33}}{177}\,(3)\Bigr\} \;\subset\; (0,\infty),
\end{align*}
and $\tr(H_{C_3,\omega}\rho_3)=\frac{12-8\sqrt{3}}{59}<0$. For $\rho_n:=\iota(\rho_3)\otimes|e_3\rangle\langle e_3|\otimes\cdots\otimes|e_{n-1}\rangle\langle e_{n-1}|$, $\rho_n$ is PPT on all $2^n$ cuts and $\tr(U_\sigma\rho_n)=0$ whenever $\sigma$ moves any $k\ge 3$ (also checked over all $24$ elements of $S_4$ in \texttt{verify.py}), so $\tr(H^{(n)}\rho_n)=\tr(L_{n,C_3,\omega}\rho_n)=\frac{12-8\sqrt{3}}{59}<0$.

Here $\iota$ is extension by zero into the larger local spaces. The embedding uses the first three coordinate vectors on each of the first three sites. Hence the additional distinct basis vectors are orthogonal to that support. More generally, to separate the cones we only need the tensor extension of the witness itself. Product expectations determine an operator uniquely since rank-one projectors span the real space of Hermitian matrices and their tensor products span the multipartite space. Every decomposable operator pairs nonnegatively with every state whose partial transposes are positive semidefinite. The negative pairing therefore excludes every decomposable representation.

\emph{(d)} Table~\ref{tab:q4} lists the exact rational coefficients of $H_4^{\mathrm{q2}}$ (on the $24$ permutations of $S_4$) and $\rho_{4,\Q}$ (on $14$ selected half-integer Hermitian commutant generators $G_k$ of $U(2)^{\otimes 4}$). The included verifier \texttt{verify.py} constructs an exact rational Hermitian Gram matrix $Q_\Q$ over $\cB_4^{(2)}$ ($48$ monomials, $20$ $\T^3$ blocks, max block size~$4$, $K=22$ constraints), checks exact symbolic equality of every monomial bucket sum with $F_{H_4^{\mathrm{q2}}}(LL^*)$, verifies every single one of the $20$ blocks of $Q_\Q$ is strictly positive definite via exact rational $LDL^*$ pivots, verifies $\tr(\rho_{4,\Q})=1$ and strict positive definiteness of $\rho_{4,\Q}$ and all seven independent $16\times 16$ partial transposes via exact rational $LDL^*$ pivots, and evaluates $\tr(H_4^{\mathrm{q2}}\rho_{4,\Q})=-\frac{15961}{315000}<0$. (We note that the general trace-polynomial/Werner-state witness bridge is due to~\cite{EggelingWerner2001,Huber2021,HuberMaassen2021,HKMV2022,RicoHuber2024}; our new result is the exact membership in the cone $\cC_{\mathrm{CB}}^{(2)}(4)$.)
\end{proof}

\begin{table}[ht]
\centering
\caption{Exact rational witness $H_4^{\mathrm{q2}}=\sum_{\sigma\in S_4}c_\sigma U_\sigma\in\cC_{\mathrm{CB}}^{(2)}(4)$ and 4-qubit PPT Werner state $\rho_{4,\Q}=\sum_k \gamma_k G_k$ (Theorem~\ref{thm:separation}(d), $\tr(H_4^{\mathrm{q2}}\rho_{4,\Q})=-\frac{15961}{315000}$). Conjugate pairs $c_{\sigma^{-1}}=\overline{c_\sigma}$ are listed once; $G_k$ are indexed as in \texttt{verify.py}.}\label{tab:q4}
\scriptsize
\setlength{\tabcolsep}{3.5pt}
\begin{tabular}{@{}lrlr@{}}
\toprule
$\sigma$ (one-line, 0-based) & $c_\sigma$ & $\sigma$ (one-line, 0-based) & $c_\sigma$ \\
\midrule
$(0,1,2,3)$ & $15/7$ & $(1,2,3,0)$ & $-1/10+i$ \\
$(0,1,3,2)$ & $1/10$ & $(1,3,0,2)$ & $15/7-i/8$ \\
$(0,2,1,3)$ & $-1/4$ & $(1,3,2,0)$ & $-5/7+3i/5$ \\
$(0,2,3,1)$ & $1/8-2i/9$ & $(2,1,0,3)$ & $1/10$ \\
$(0,3,2,1)$ & $1/2$ & $(2,1,3,0)$ & $-1-5i/8$ \\
$(1,0,2,3)$ & $-13/9$ & $(2,3,0,1)$ & $1/2$ \\
$(1,0,3,2)$ & $11/10$ & $(2,3,1,0)$ & $-3/4+5i/8$ \\
$(1,2,0,3)$ & $0$ & $(3,1,2,0),\, (3,2,1,0)$ & $1/2,\; 1/10$ \\
\midrule
\multicolumn{4}{@{}l@{}}{$\rho_{4,\Q}$ coeffs $(k:\gamma_k)$: $0\!:\!\frac{161}{4000}$, $1\!:\!-\frac{1}{1000}$, $2\!:\!\frac{9}{500}$, $3\!:\!-\frac{2}{125}$, $4\!:\!\frac{3}{1000}$, $6\!:\!\frac{49}{1000}$, $7\!:\!-\frac{1}{50}$,} \\
\multicolumn{4}{@{}l@{}}{$8\!:\!-\frac{21}{1000}$, $9\!:\!\frac{3}{1000}$, $10\!:\!\frac{23}{1000}$, $11\!:\!-\frac{1}{40}$, $12\!:\!-\frac{7}{200}$, $13\!:\!\frac{7}{1000}$, $19\!:\!\frac{1}{50}$.} \\
\bottomrule
\end{tabular}
\end{table}

\begin{proof}[Proof of Theorem~\ref{thm:phase}]

At two sites positivity means $c_0\ge0$ and $c_0+c_1\ge0$ for the identity and swap coefficients. Write the operator as $c_0(I-\mathrm{swap})+(c_0+c_1)\mathrm{swap}$. The first summand is positive semidefinite and the swap is a partial transpose of the projector on the unnormalized maximally entangled vector.

\emph{(b)} Follows immediately from Theorems~\ref{thm:n3-exact} and~\ref{thm:separation}(c).

For (c), the positivity of~\eqref{eq:rota2} has a geometric proof. Normalize the Gram vectors to unit length by homogeneity (a zero vector gives zero). For the orthogonal projectors $P_i=v_iv_i^*$ the minors equal $\|P_i-P_j\|_F^2/2$. Euclidean distances $d_{ij}$ obey
\[
 d_{01}d_{23}\le d_{02}d_{13}+d_{03}d_{12}.
\]
Indeed translate point zero to the origin and use the triangle inequality after inversion $x\mapsto x/\|x\|^2$, which divides a distance by the product of the two norms. Coincidences follow by continuity. Square and apply $(u+v)^2\le2(u^2+v^2)$.
For the obstruction, \texttt{verify.py} constructs an exact rational vector $y_\Q\in\Q(i)^{56}$ whose associated dual block matrix $Y_\Q(y_\Q)$ is strictly positive definite across all $47$ blocks of $\cB_4$ (verified by exact rational $LDL^*$ pivots) and satisfies $\langle y_\Q, b_{F_{\mathrm{Rota},2}}\rangle=-\frac{101}{1250}<0$. For any $Q\succeq 0$ representing $F_{\mathrm{Rota},2}$ in $\cC_{\mathrm{CB}}(4)$, we would have $0\le\langle Y_\Q,Q\rangle=\langle y_\Q, b_{F_{\mathrm{Rota},2}}\rangle<0$, a contradiction; thus $F_{\mathrm{Rota},2}\notin\cC_{\mathrm{CB}}(4)$.

Finally, for any $n\ge 4$, the lifted form $G_n(A):=F_{\mathrm{Rota},2}(A_{[4]})\prod_{k=5}^n A_{kk}$ lies in $\POS_n(\C)$. If $G_n\in\cC_{\mathrm{CB}}(n)$, setting $r_5=\dots=r_n=1$ and $L_{kj}=0$ for all $k\ge 5, j<k$ restricts the Gram matrix to the sub-basis $\cB_4\cdot r_5\cdots r_n\subset\cB_n$, placing $F_{\mathrm{Rota},2}\in\cC_{\mathrm{CB}}(4)$, contradiction. Combined with Theorem~\ref{thm:separation}(c), $\cP_{\mathrm{PT}}(n,n)\subsetneq\cC_{\mathrm{CB}}(n)\subsetneq\POS_n(\C)$ for all $n\ge 4$.
\end{proof}

\begin{corollary}
For every $3\le d\le n$, and for $d=2$ with $n\ge4$, decomposability is strictly stronger than membership in $\cC_{\mathrm{CB}}^{(d)}(n)$.
\end{corollary}
\begin{proof}
For $d\ge3$ use the same three-site permutation operator in dimension $d$ and embed the test state using three basis vectors. For $d=2$ use the four-site pair. Append identities to the operator and normalized identity states to the test state. The negative pairing is unchanged, and partial transposes preserve positivity. Each new diagonal Gram factor is a sum of squares in the new row, preserving membership. If a positive definite test state on every cut is desired, mix in a sufficiently small positive amount of the normalized global identity.
\end{proof}
\begin{remark}
The same principal-minor obstruction works in every local dimension $4\le d\le n$. Restrict the last $n-4$ rows of $L$ to the first coordinate vector. A putative sum of squares restricts to a sum of squares in the first four rows, as the diagonal Gram factors on the remaining rows are all one. The first four rows still range over every triangular four-site factor.
\end{remark}
\section{Reproducing the certificates}
To index the state in Table~\ref{tab:q4}, traverse the permutations in lexicographic one-line order starting with index zero, skipping any inverse already visited. Record $U_p$ for an involution. Otherwise record $(U_p+U_{p^{-1}})/2$ and $i(U_p-U_{p^{-1}})/2$ in that order. The table gives the nonzero coefficients in this list.
Run \texttt{python verify.py} with Python 3.12, NumPy, SciPy, SymPy and mpmath. Equal products of a conjugated basis monomial and a basis monomial give one coefficient constraint. The four-qubit calculation rounds a candidate matrix, then distributes each coefficient residual equally over its entries before checking the identities exactly. For the separating functional the script forms each block from the functional values of the same products. Numerical searches supply candidates only. Exact rational elimination checks the pivots and pairing. A second algebraic expansion checks the principal-minor inequality independently of the geometric argument.

\section*{Project and research support}
Akram Younso directed this AI-assisted project and is the contact for correspondence. AI systems developed the mathematical arguments, drafted the text and assisted with verification. The scripts check the specified calculations. The general proofs are written arguments.
We welcome research support, particularly computing time and access to advanced AI models for further mathematical work and formal verification.
\end{document}